\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[hmargin=1.1in,vmargin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\cM}{\mathcal M}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\diag}{\operatorname{diag}}

\title[Family trees and total effective size]{The family trees of $4d-2$ lineages determine\\ the total effective size of $d$ communities}
\author{Chris Ozols}
\date{December 31, 2026}

\begin{document}

\begin{abstract}
Trace the ancestral lines of $n$ people who live in the same community today. Two lines tend to meet sooner if the population was smaller, but also if ancestors moved less between communities. How many lines must be traced together to tell these effects apart? We study this in the structured coalescent with $d$ communities. Going back in time, each line moves from community $i$ to community $j$ at a rate $m_{ij}(t)\ge0$, and each pair of lines in community $i$ merges at a rate $c_i(t)>0$. The effective size of community $i$ is $1/c_i(t)$. The $m_{ij}$ are continuous, and the $c_i$ are continuous and, at positive times, continuously differentiable. Otherwise the rates are arbitrary and unknown. We are given the exact law of the family tree with its merger times, but not where the lines were. We prove that the law for $4d-2$ lines determines the total effective size $\sum_i1/c_i(t)$ at every time $t\ge0$, if $d$ is known and if at all times a line in the sampled community can move directly to every other community at a positive rate. If only a bound $D$ for the number of communities is known, then, without the condition on direct moves, the law for $4D-2$ lines determines at every time $t>0$ how many communities a line can have reached and their total effective size. On the other hand, $D-2$ lines are not always enough in the second setting if $D\ge3$. In the first setting, $\lfloor d/2\rfloor$ lines are not always enough if $d\ge4$. These results have been proved formally in Lean~4. The smallest sufficient numbers are not known. The results are about exact laws and not about estimation from data. The question and the proofs were found by AI systems, as described in Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}

Ancestral lines tend to meet sooner if fewer people contributed to later generations. They also tend to meet sooner if ancestors stayed in the same community. So an early meeting can be a sign of a small population or of little movement. If one traces only two lines, the two explanations cannot be separated: for every population that is divided into communities there is a single well-mixed population, with a size that changes in time, for which the time to the common ancestor of a pair has the same law~\cite[Section~2]{MN23}. Three lines are enough to distinguish a symmetric island model, with at least two islands of constant size and a constant positive migration rate, from a single population of changing size~\cite{GRP19}. We ask what larger family trees reveal when nothing is assumed to be symmetric or constant. Is there a number of lines, depending only on the number of communities, for which the law of the family tree determines the total size of the population at every past time, however sizes and movement changed?

\subsection*{The model}
We use the structured coalescent with rates that change in time; for this kind of model see~\cite{RMG18}. Let $d\ge1$. The communities are numbered by $[d]=\{0,\dots,d-1\}$, and $0$ is the community that is sampled. Time $t\ge0$ runs into the past. A \emph{history} on $d$ communities consists of
\begin{itemize}
\item merger rates $c_i\colon[0,\infty)\to(0,\infty)$ for $i\in[d]$, which are continuous on $[0,\infty)$ and continuously differentiable on $(0,\infty)$;
\item movement rates $m_{ij}\colon[0,\infty)\to[0,\infty)$ for $i\ne j$, which are continuous. We put $m_{ii}=0$.
\end{itemize}
The \emph{effective size} of community $i$ is $N_i(t)=1/c_i(t)$. A history has \emph{direct access} if $m_{0j}(t)>0$ for all $j\neq0$ and all $t\ge0$.

All $n$ lines, with labels $1,\dots,n$, are in community $0$ at time $0$. Each line moves from $i$ to $j$ at rate $m_{ij}(t)$, independently of the others. Each pair of lines that are both in $i$ merges at rate $c_i(t)$, and the merged line stays in $i$ and continues as one line. If $a$ and $b$ merge, the merged line keeps one of the two labels, say $a$, and the label $b$ is deleted.

A \emph{partial tree} is a list $h=((t_1,a_1,b_1),\dots,(t_k,a_k,b_k))$ with $k\ge0$ and $0<t_1<\dots<t_k$ such that $a_j\ne b_j$ are labels that have not been deleted before $t_j$. At time $t_j$ the lines $a_j$ and $b_j$ merge and $b_j$ is deleted. Let $S_h$ be the set of labels that remain, and let $t_h=t_k$, or $t_h=0$ if $k=0$. For $t>t_h$ let $p(h;t)$ be the density, with respect to $dt_1\cdots dt_k$, of the event that the mergers up to time $t$ are exactly those in $h$. The formal definition is~\eqref{eq:density} below. Which label is kept at a merger is only a convention for recording the tree. Two partial trees that differ only in these choices, with the later labels changed accordingly, describe the same event and have the same density. Two histories, possibly with different numbers of communities, have \emph{the same $n$-line law} if their densities $p(h;t)$ agree for all partial trees $h$ for $n$ lines and all $t>t_h$. So we know the exact law of the labeled tree with its merger times up to every time $t$, and we do not know any locations. We do not assume that all lines merge in the end.

Let $\pi_i(t)$ be the probability that a single line, which starts in $0$ at time $0$, is in $i$ at time $t$. The set of \emph{reached communities} at time $t$ is $J_t=\{i\in[d]:\pi_i(t)>0\}$.

\subsection*{Results}

\begin{theorem}\label{thm:total}
Let $d\ge1$. If two histories on $d$ communities both have direct access and have the same $(4d-2)$-line law, then their total effective sizes $\sum_{i\in[d]}N_i(t)$ agree for every $t\ge0$.
\end{theorem}

Here $d$ is known, since both histories have $d$ communities. The second theorem needs only a bound.

\begin{theorem}\label{thm:reached}
Let $D\ge1$, and consider two histories, each on at most $D$ communities. The numbers of communities may differ, and direct access is not assumed. If the two histories have the same $(4D-2)$-line law, then for every $t>0$ they have the same number $|J_t|$ of reached communities and the same total effective size $\sum_{i\in J_t}N_i(t)$ of these communities.
\end{theorem}

The proof gives a formula for the total, see~\eqref{eq:formula}. In both theorems, a sufficient number of lines has to grow at least linearly with the number of communities:

\begin{theorem}\label{thm:lower}
{\rm(a)} Let $D\ge3$. There are two histories with constant rates, one on $D-1$ and one on $D$ communities, that have the same $n$-line law for all $n\le D-2$. Both have direct access, and all effective sizes are $1$. So at every time $t>0$ the numbers of reached communities are $D-1$ and $D$, and the total effective sizes are $D-1$ and $D$ as well.

{\rm(b)} Let $d\ge4$. There are two histories on $d$ communities with constant rates, with direct access and with the same movement rates, that have the same $n$-line law for all $n\le\lfloor d/2\rfloor$ but different total effective sizes.

In both parts, $m_{ij}=0$ for all $i\ne0$.
\end{theorem}

So the smallest number that is sufficient in Theorem~\ref{thm:reached} lies between $D-1$ and $4D-2$ for $D\ge3$, and the one in Theorem~\ref{thm:total} lies between $\lfloor d/2\rfloor+1$ and $4d-2$ for $d\ge4$. We do not know either of them for general $D$ or $d$.

\begin{remark}[Two lines]\label{rem:two}
A single line never merges, so for $d=1$ the smallest sufficient number is $2$. For $d\ge2$ two lines are not always enough in Theorem~\ref{thm:total}. This follows quickly from the known argument for pairs in~\cite[Section~2]{MN23}, and it is not formalized in Lean. Take two histories $A$ and $B$ on $d$ communities with constant rates, with $m_{ij}>0$ for all $i\ne j$, with the same $c_0$ and with different totals. Let $e^{-\Lambda_A(t)}$ and $e^{-\Lambda_B(t)}$ be the probabilities that two lines have not merged by time $t$. The functions $\Lambda_A$ and $\Lambda_B$ are smooth with positive derivative, they start at $0$ with derivative $c_0$, and they tend to infinity. Let $\varphi=\Lambda_B^{-1}\circ\Lambda_A$. The history with the rates of $B$ multiplied by $\varphi'(t)$ has the same two-line law as $A$. Since $\varphi'(0)=1$, its total at time $0$ is that of $B$.
\end{remark}

\subsection*{Idea of the proof}
Movement enters the law of the tree in a complicated way. We remove it with a comparison of four lines. Take two pairs of lines and look at a short time interval. Each pair may merge at the beginning or at the end of it. Movement affects the two pairs separately, so it cancels in the signed sum over the four cases, and so do the changes of the rates. What does not cancel are mergers \emph{between} the pairs. There are $4$, $2$, $2$ or $1$ ways to choose one line from each pair, depending on how many pairs have already merged, and $4-2-2+1=1$. The remaining term is nonzero only if all four lines are in the same community. This gives groups of lines that are known to be together, and a determinant then forces different groups into different communities.

\subsection*{Limits of the result}
The theorems need the exact law. They say nothing about how many observed trees are needed to estimate the total, and they give no error bound if the law is known only approximately. All lines are sampled at the same time in the same community. The theorems determine a total and a number of communities, but not the single sizes and not the movement rates. Communities that a line cannot have reached leave no trace in the data, so Theorem~\ref{thm:reached} cannot count them. The examples in Theorem~\ref{thm:lower} have movement rates that are zero. We do not prove a lower bound that grows with $d$ for histories in which all movement rates are positive. In the same work the AI systems also studied an error bound for laws that are known only approximately, the recovery of all sizes and movement rates from more lines, or from five lines for typical histories, and examples with $d\ge3$ and positive rates in which three lines do not show a decline of the total. These long arguments are not part of this paper, and we do not claim them here.

\subsection*{Related work}
Rodr\'iguez et al.~\cite{RMG18} study the inverse of the merger rate of a pair in a structured coalescent whose parameters can change in time. In a well-mixed population this is the population size. In a divided population it need not follow the total size, and Jouniaux et al.~\cite{JAB26} find examples in which changes in one do not match changes in the other. Arredondo et al.~\cite{AMN21} fit symmetric island models with piecewise constant migration to such curves, and they note that changes of the migration rate and of the community size have ``confounding effects'' on the curve. Grusea et al.~\cite{GRP19} prove the result on three lines quoted above, and Mazet and No\^us~\cite{MN23} review it: more than two lines are enough to distinguish such an island model from one well-mixed population.

In some symmetric models with constant rates the total size can be read off from a mean. Strobeck~\cite{Str87} showed this for the expected number of nucleotide differences between two genes from one community, in a class of models that contains the island model and the circular stepping-stone model: it does not depend on the migration rates. Wilkinson-Herbots~\cite{WH03} gives conditions of symmetry and regularity under which the mean merger time of such a pair is that of an unstructured population of the same total size.

For one well-mixed population whose size is continuous from the right and constant on each of at most $K$ time intervals, Bhaskar and Song~\cite[Corollary~7]{BS14} show that the expected times to the first merger for samples of $2,\dots,n$ lines determine the size function if $n\ge2K$. Kim et al.~\cite{KKM19} count something else, namely independent observations of pairs. They show that the number needed to recover the sizes of subpopulations without migration between them can grow exponentially with the number of subpopulations. Liang and Terhorst~\cite{LT26} compute the rate of the first merger for several lines in models with migration, and they use the Fisher information to judge numerically which parameters are locally identifiable. Shen and Novembre~\cite{SN25} find relations for pairs in samples from different times that depend only on the migration rates. In a classical relative of our question, Gilbert~\cite{Gil59} studied the identifiability of functions of finite Markov chains, where one also sees only a part of the state. There the chain is homogeneous in time and nothing merges.

The proof of Theorem~\ref{thm:lower} uses two lists of positive numbers of different lengths with the same first power sums. Such devices are known. Acharya et al.~\cite[Lemma~20]{AOST17} obtain lists with equal power sums by changing the constant term of a polynomial. Wu and Yang~\cite{WY19} use random variables with equal moments to show that the number of categories of a distribution is hard to estimate. Vandermeulen and Scott~\cite{VS15} show that groups of $2m-1$ observations from the same component determine a mixture of $m$ distributions among all mixtures of at most $m$ distributions, and that groups of $2m-2$ do not always do so.

\section{The equations}\label{sec:model}

We now define the densities $p(h;t)$. Let $n\ge0$. A \emph{configuration} is an element $x=(x_1,\dots,x_n)$ of $[d]^n$, and $x^{a\to i}$ is $x$ with $x_a$ replaced by $i$. Put
\[
r_t(i,j)=\begin{cases}c_i(t)&\text{if }i=j,\\0&\text{if }i\neq j,\end{cases}
\qquad K_S(t,x)=\sum_{\substack{a,b\in S\\a<b}}r_t(x_a,x_b)
\]
for $S\subseteq\{1,\dots,n\}$. For a function $\rho$ on $[d]^n$ let
\begin{equation}\label{eq:A}
(A_S(t)\rho)(x)=\sum_{a\in S}\sum_{i\in[d]}\bigl(m_{i\,x_a}(t)\,\rho(x^{a\to i})-m_{x_a\,i}(t)\,\rho(x)\bigr)-K_S(t,x)\,\rho(x).
\end{equation}
For every partial tree $h$ we define functions $\rho_h(t)$ on $[d]^n$ for $t\ge t_h$. They are continuous in $t\ge t_h$ and satisfy
\begin{equation}\label{eq:rho}
\rho_h'(t)=A_{S_h}(t)\rho_h(t)\qquad(t>t_h).
\end{equation}
The initial value for the empty tree $\varnothing$ is $\rho_\varnothing(0,x)=1$ if $x=(0,\dots,0)$ and $0$ otherwise. If $h$ arises from $h'$ by adding the merger $(u,a,b)$ at the end, then
\begin{equation}\label{eq:merge}
\rho_h(u,x)=r_u(x_a,x_b)\,\rho_{h'}(u,x).
\end{equation}
Finally,
\begin{equation}\label{eq:density}
p(h;t)=\sum_{x\in[d]^n}\rho_h(t,x)\qquad(t>t_h).
\end{equation}
These are the forward equations of the process described above. The number $\rho_h(t,x)$ is the density of the event that the mergers up to time $t$ are those in $h$, that each remaining line $a$ is in $x_a$ at time $t$, and that each deleted label $b$ was in $x_b$ when it was deleted. A deleted label is frozen: it does not move, it does not take part in mergers, and in~\eqref{eq:density} we sum over its position. For $n=1$ we get $\pi_i(t)=\rho_\varnothing(t,(i))$, and so
\begin{equation}\label{eq:one}
\pi_i(0)=\one(i=0),\qquad\pi_i'=\sum_{j\in[d]}(m_{ji}\pi_j-m_{ij}\pi_i).
\end{equation}

The next theorem says that histories exist and that these equations have unique solutions. It is standard.

\begin{theorem}\label{thm:model}
{\rm(a)} For every $d\ge1$ there is a history on $d$ communities with direct access.

{\rm(b)} Consider a history on $d\ge1$ communities, and let $n\ge0$, $S\subseteq\{1,\dots,n\}$, $s\ge0$ and $\rho_0\colon[d]^n\to\R$. There is exactly one continuous function $u$ on $[s,\infty)$ with values in the functions on $[d]^n$ such that $u(s)=\rho_0$ and $u'(t)=A_S(t)u(t)$ for $t>s$. If $\rho_0\ge0$, then $u(t)\ge0$ for all $t\ge s$.
\end{theorem}

\begin{proof}
For (a) take $c_i=1$ and $m_{ij}=1$ for $i\ne j$. In (b) we have a finite linear system whose coefficients are continuous on $[s,\infty)$, so there is exactly one solution. Let $T>s$. The coefficients of $A_S(t)$ outside the diagonal are nonnegative. Choose $\lambda$ such that all diagonal coefficients of $A_S(t)+\lambda$ are nonnegative for $s\le t\le T$. Then $v(t)=e^{\lambda(t-s)}u(t)$ is the limit of the iteration $v_0=\rho_0$, $v_{k+1}(t)=\rho_0+\int_s^t(A_S+\lambda)v_k$, and all $v_k$ are nonnegative if $\rho_0\ge0$.
\end{proof}

We write $u\ge0$ if all values of $u$ are nonnegative. Theorem~\ref{thm:model}(b) and the variation of constants formula give a comparison principle. If $w$ and $g$ are continuous on $[0,T]$, then
\begin{equation}\label{eq:compare}
w'=A_Sw+g\ \text{ on }(0,T],\quad g\ge0,\quad w(0)\ge0\qquad\Longrightarrow\qquad w\ge0\ \text{ on }[0,T].
\end{equation}

\begin{lemma}\label{lem:support}
{\rm(a)} We have $0\in J_t$ for all $t\ge0$. With direct access, $J_t=[d]$ for all $t>0$.

{\rm(b)} Let $n\ge1$ and $t\ge0$. Then $\rho_\varnothing(t,x)>0$ if and only if $x_a\in J_t$ for $a=1,\dots,n$.
\end{lemma}

\begin{proof}
(a) By~\eqref{eq:one} and $\pi_j\ge0$ we have $\pi_0'\ge-(\sum_jm_{0j})\pi_0$, and $\pi_0(0)=1$. So $\pi_0>0$. Suppose that there is direct access and that $\pi_j(t)=0$ for some $j\ne0$ and $t>0$. Then $\pi_j$ has a minimum at $t$, so $\pi_j'(t)=0$. But~\eqref{eq:one} gives $\pi_j'(t)\ge m_{0j}(t)\pi_0(t)>0$.

(b) Let $S=\{1,\dots,n\}$, $q=\rho_\varnothing$ and $\Pi(t,x)=\prod_{a=1}^n\pi_{x_a}(t)$. Then $\Pi(0)=q(0)$, and the product rule and~\eqref{eq:one} give $\Pi'=A_S\Pi+K_S\Pi$. Let $T>0$ and let $C$ be an upper bound for $K_S$ on $[0,T]$. The functions $\Pi-q$ and $q-e^{-Ct}\Pi$ vanish at $t=0$ and satisfy
\[
(\Pi-q)'=A_S(\Pi-q)+K_S\Pi,\qquad(q-e^{-Ct}\Pi)'=A_S(q-e^{-Ct}\Pi)+(C-K_S)e^{-Ct}\Pi .
\]
By~\eqref{eq:compare}, $e^{-Ct}\Pi\le q\le\Pi$ on $[0,T]$. So $q(t,x)>0$ if and only if $\Pi(t,x)>0$.
\end{proof}

\section{What the law tells us about expectations}\label{sec:tests}

In this section we fix $n\ge1$ and two histories $A$ and $B$ with the same $n$-line law. They may have different numbers $d_A$ and $d_B$ of communities. A \emph{test} $f$ consists of a function $f(t,x)$ of $t>0$ and $x\in[d_A]^n$ and a function $f(t,x)$ of $t>0$ and $x\in[d_B]^n$. We use the same letter for both. All formulas are to be read in $A$ and in $B$, each time with the rates of that history. We say that $f$ is continuous or $C^1$ if this is true for both functions as functions of $t>0$. Let $\ip\rho f=\sum_x\rho(x)f(x)$.

For $S\subseteq\{1,\dots,n\}$, a test $f$ is \emph{matched on $S$} if for every partial tree $h$ with $S_h=S$ and every $t>t_h$ the number $\ip{\rho_h(t)}{f(t)}$ is the same in $A$ and in $B$. Let $\cM_0(S)$ and $\cM_1(S)$ be the vector spaces of all continuous and of all $C^1$ tests that are matched on $S$. By~\eqref{eq:density} the constant test $1$ is in $\cM_1(S)$ for all $S$. There are two rules to obtain more matched tests.

\begin{lemma}\label{lem:rules}
{\rm(a)} Let $a\ne b$ be in $S$ and $k\in\{0,1\}$. If $f\in\cM_k(S\setminus\{b\})$, then $r_t(x_a,x_b)f\in\cM_k(S)$.

{\rm(b)} If $f\in\cM_1(S)$, then $\Delta_Sf\in\cM_0(S)$, where
\[
(\Delta_Sf)(t,x)=\partial_tf(t,x)+\sum_{a\in S}\sum_{j\in[d]}m_{x_a\,j}(t)\bigl(f(t,x^{a\to j})-f(t,x)\bigr)-K_S(t,x)f(t,x).
\]
\end{lemma}

\begin{proof}
(a) Let $S_h=S$ and $u>t_h$, and let $h^+$ be $h$ with the merger $(u,a,b)$ added. Then $\ip{\rho_{h^+}(t)}{f(t)}$ is the same in $A$ and in $B$ for all $t>u$. We let $t\to u$ and use~\eqref{eq:merge}. So $\sum_xr_u(x_a,x_b)\rho_h(u,x)f(u,x)$ is the same in $A$ and in $B$. The factor $r_t(x_a,x_b)$ is $C^1$ in $t>0$.

(b) For $S_h=S$ we differentiate $\ip{\rho_h(t)}{f(t)}$ with respect to $t>t_h$ and use~\eqref{eq:rho}. It remains to note that $\ip{A_S\rho}f=\ip\rho{\Delta_Sf-\partial_tf}$. In the terms with $m_{i\,x_a}\rho(x^{a\to i})f(x)$ this follows by renaming $y=x^{a\to i}$ and $j=x_a$, so that $x=y^{a\to j}$ and $i=y_a$.
\end{proof}

The next lemma is the comparison of four lines. It removes the movement.

\begin{lemma}\label{lem:four}
Let $a,a',b,b'$ be four different labels in $S$, and let $f\in\cM_1(S\setminus\{a',b'\})$. Then the test
\[
\one(x_a=x_{a'}=x_b=x_{b'})\,c_{x_a}(t)^3\,f(t,x)
\]
is in $\cM_1(S)$.
\end{lemma}

\begin{proof}
Let $\alpha=r_t(x_a,x_{a'})$ and $\beta=r_t(x_b,x_{b'})$, and put
\[
g=\alpha\,\Delta_{S\setminus\{a'\}}(\beta f)+\beta\,\Delta_{S\setminus\{b'\}}(\alpha f)-\alpha\beta\,\Delta_{S\setminus\{a',b'\}}f-\Delta_S(\alpha\beta f).
\]
By Lemma~\ref{lem:rules}, each of the four terms is in $\cM_0(S)$. For instance, $\beta f\in\cM_1(S\setminus\{a'\})$ by~(a), then $\Delta_{S\setminus\{a'\}}(\beta f)\in\cM_0(S\setminus\{a'\})$ by~(b), and~(a) can be used again. We compute $g$ at a point $(t,x)$.

\emph{Derivatives with respect to $t$.} They contribute $\alpha(\beta f)'+\beta(\alpha f)'-\alpha\beta f'-(\alpha\beta f)'=0$.

\emph{Movement.} Let $l\in S$ and $y=x^{l\to j}$. The four terms of $g$ contain the common factor $m_{x_l\,j}(t)$ times
\[
\begin{array}{lll}
\text{(i)}&\alpha(x)\bigl(\beta(y)f(y)-\beta(x)f(x)\bigr)&\text{if }l\ne a',\\
\text{(ii)}&\beta(x)\bigl(\alpha(y)f(y)-\alpha(x)f(x)\bigr)&\text{if }l\ne b',\\
\text{(iii)}&-\alpha(x)\beta(x)\bigl(f(y)-f(x)\bigr)&\text{if }l\ne a'\text{ and }l\ne b',\\
\text{(iv)}&-\alpha(y)\beta(y)f(y)+\alpha(x)\beta(x)f(x)&\text{for all }l.
\end{array}
\]
If $l\notin\{b,b'\}$, then $\beta(y)=\beta(x)$. So (ii) and (iv) cancel, and so do (i) and (iii), which are both present or both absent. If $l\in\{b,b'\}$, then $\alpha(y)=\alpha(x)$. So (i) and (iv) cancel, and so do (ii) and (iii), which are again both present or both absent.

\emph{Mergers.} What remains is
\[
g=\alpha\beta f\,\bigl(K_S-K_{S\setminus\{a'\}}-K_{S\setminus\{b'\}}+K_{S\setminus\{a',b'\}}\bigr)=\alpha\beta f\,r_t(x_{a'},x_{b'}),
\]
because a pair of labels is counted $1-1-1+1=0$ times if it contains neither $a'$ nor $b'$, $1-1=0$ times if it contains exactly one of them, and once if it is $\{a',b'\}$. The product $r_t(x_a,x_{a'})\,r_t(x_b,x_{b'})\,r_t(x_{a'},x_{b'})$ is $c_{x_a}(t)^3$ if the four locations are equal and $0$ otherwise. So $g$ is the test in the lemma. It is $C^1$, and hence it is in $\cM_1(S)$.
\end{proof}

\section{A determinant, and the proof of Theorems~\ref{thm:total} and~\ref{thm:reached}}\label{sec:det}

Let $D\ge1$ and $n=4D-2$, and let $1\le r\le D$. Since $4r-2\le n$, we can choose different labels
\[
a_1,\dots,a_r,\qquad b_1,\dots,b_r,\qquad u_1,\dots,u_{r-1},\qquad v_1,\dots,v_{r-1}
\]
in $\{1,\dots,n\}$. For $z\in\R$ let
\begin{align*}
w_z(t,x)&=\det\bigl(r_t(x_{a_i},x_{b_j})+z\bigr)_{i,j=1}^r,\\
G(t,x)&=\prod_{g=1}^{r-1}\one(x_{a_g}=x_{u_g}=x_{b_g}=x_{v_g})\,c_{x_{a_g}}(t)^3,\\
F_r(z,t)&=\sum_{x\in[d]^n}\rho_\varnothing(t,x)\,G(t,x)\,w_z(t,x)\qquad(t>0).
\end{align*}

\begin{lemma}\label{lem:observable}
If two histories have the same $n$-line law, then $F_r(z,t)$ is the same for both, for all $1\le r\le D$, $z\in\R$ and $t>0$.
\end{lemma}

\begin{proof}
Let $S$ contain all labels $a_i$ and $b_i$. We expand the determinant and every product in it:
\[
w_z(t,x)=\sum_{\tau}\sgn(\tau)\sum_{I\subseteq\{1,\dots,r\}}z^{r-|I|}\prod_{i\in I}r_t(x_{a_i},x_{b_{\tau(i)}}),
\]
where $\tau$ runs over the permutations of $\{1,\dots,r\}$. The labels in one product are all different. So we obtain the product from the constant test $1$ in $\cM_1(S\setminus\{b_{\tau(i)}:i\in I\})$ by using Lemma~\ref{lem:rules}(a) once for each $i\in I$. Hence $w_z\in\cM_1(S)$.

We take for $S$ the set of all $n$ labels without $u_1,\dots,u_{r-1},v_1,\dots,v_{r-1}$. Then we use Lemma~\ref{lem:four} for $g=1,\dots,r-1$ with the labels $a_g,u_g,b_g,v_g$ in place of $a,a',b,b'$. Each step adds $u_g$ and $v_g$ to the set. At the end, $Gw_z\in\cM_1(\{1,\dots,n\})$. The claim is the definition of this for the empty tree.
\end{proof}

\begin{lemma}\label{lem:evaluate}
For a history on at most $D$ communities let $t>0$, $m=|J_t|$ and $W=\sum_{i\in J_t}N_i(t)$. Then $F_r(0,t)\ge0$ for $1\le r\le D$, with $F_r(0,t)>0$ if and only if $r\le m$. Moreover, $F_m(1,t)=(1+W)F_m(0,t)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:support}(a), $m\ge1$. We have $\rho_\varnothing\ge0$ and $G\ge0$. Let $x$ be a configuration with $\rho_\varnothing(t,x)G(t,x)>0$. By Lemma~\ref{lem:support}(b) all $x_a$ are in $J_t$. The two lists $(x_{a_1},\dots,x_{a_r})$ and $(x_{b_1},\dots,x_{b_r})$ agree in the first $r-1$ places. If one of them contains a community twice, then the matrix has two equal rows or columns, and $w_z(t,x)=0$ for all $z$. Now suppose that no list contains a community twice.

Let $z=0$. If $x_{a_r}\ne x_{b_r}$, then $x_{a_r}$ is different from all $x_{b_j}$, the last row of the matrix is zero, and $w_0(t,x)=0$. If $x_{a_r}=x_{b_r}$, then the matrix is diagonal and $w_0(t,x)=\prod_ic_{x_{a_i}}(t)>0$. So all terms of $F_r(0,t)$ are nonnegative, and a positive term gives $r$ different elements of $J_t$. Conversely, let $r\le m$ and let $j_1,\dots,j_r\in J_t$ be different. The configuration with $x_{a_i}=x_{b_i}=j_i$ and $x_{u_g}=x_{v_g}=j_g$, and with all other $x_a=0$, gives a positive term.

Now let $r=m$. Then both lists contain every element of $J_t$ exactly once. They agree in the first $m-1$ places, so they are equal. With $h_i=c_{x_{a_i}}(t)$ the matrix is $\diag(h_1,\dots,h_m)$ plus $z$ times the matrix in which all entries are $1$, and by the matrix determinant lemma
\[
w_z(t,x)=\Bigl(\prod_{i=1}^mh_i\Bigr)\Bigl(1+z\sum_{i=1}^m\frac1{h_i}\Bigr)=(1+zW)\,w_0(t,x).
\]
So every term of $F_m(1,t)$ is $1+W$ times the corresponding term of $F_m(0,t)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:reached}]
Let $t>0$. By Lemma~\ref{lem:evaluate}, $|J_t|$ is the largest $r\le D$ with $F_r(0,t)>0$, and with $m=|J_t|$
\begin{equation}\label{eq:formula}
\sum_{i\in J_t}N_i(t)=\frac{F_m(1,t)}{F_m(0,t)}-1 .
\end{equation}
By Lemma~\ref{lem:observable} both numbers are the same for the two histories.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:total}]
We use Theorem~\ref{thm:reached} with $D=d$. By Lemma~\ref{lem:support}(a), $J_t=[d]$ for all $t>0$ in both histories. So the total effective sizes agree for $t>0$. They are continuous on $[0,\infty)$, so they also agree for $t=0$.
\end{proof}

For example, let $d=r=2$, so that $n=6$. A configuration contributes only if $a_1,b_1,u_1,v_1$ are in one community $i$ and $a_2,b_2$ are in the other community $j$. Then $w_z=(c_i+z)(c_j+z)-z^2=c_ic_j\bigl(1+z(N_i+N_j)\bigr)$.

\section{Lower bounds}\label{sec:lower}

In this section we prove Theorem~\ref{thm:lower}. A \emph{star} is a history with constant rates in which $m_{0l}=s_l>0$ for $l=1,\dots,q$ and all other movement rates are zero. We call the communities $1,\dots,q$ \emph{leaves}. A line that has moved to a leaf stays there. We divide the leaves into two classes. The merger rates are $c_0$ in community $0$, $\gamma_1$ in the leaves of class $1$ and $\gamma_2$ in the leaves of class $2$.

\begin{lemma}\label{lem:star}
The $n$-line law of a star depends only on $c_0,\gamma_1,\gamma_2$, on the sum $\sigma=\sum_{l=1}^qs_l$, and on the sums of $s_l^K$ over the leaves of class $1$ and over the leaves of class $2$ for $2\le K\le n$.
\end{lemma}

\begin{proof}
Fix a partial tree $h$ and $t>t_h$. In~\eqref{eq:A} we separate the terms with $\rho(x^{a\to i})$ from the others and iterate the variation of constants formula. Every line moves at most once, so this writes $p(h;t)$ as a finite sum of integrals over all possible sets $E$ of moves. A move $e\in E$ is given by the label of the line and the time of the move. For each $E$ we also sum over the leaves $l(e)$ to which the moves go. The integrand is the product of
\begin{itemize}
\item the rate $s_{l(e)}$ for every move $e\in E$;
\item for every merger in $h$, the merger rate of the community in which the two lines are at that time, or $0$ if they are not in the same community;
\item $\exp\bigl(-\int_0^t(\sigma n_0(v)+K(v))\,dv\bigr)$, where at time $v$ there are $n_0(v)$ lines in community $0$, and $K(v)$ is the sum of the merger rates of all pairs of lines that are in the same community.
\end{itemize}
The lines that make different moves are ancestral to disjoint nonempty sets of the $n$ original lines. So $E$ has at most $n$ elements.

Fix $E$. The map $e\mapsto l(e)$ is given by a partition of $E$ into blocks, where two moves are in the same block if they have the same destination, and by different leaves $l_C$ for the blocks $C$. If a block has only one element, then its leaf never contains more than one line, and its merger rate does not occur. So the last two factors depend only on $E$, on the partition, on the classes of the leaves $l_C$ with $|C|\ge2$, and on $c_0,\gamma_1,\gamma_2$ and $\sigma$. The product of the first factors is $\prod_Cs_{l_C}^{|C|}$. It remains to consider the sums
\[
M=\sum\prod_{C}s_{l_C}^{|C|}
\]
over all choices of different leaves $l_C$, where for $|C|\ge2$ the leaf $l_C$ runs over one prescribed class.

We show by induction on the number of blocks that $M$ is a polynomial in the sums named in the lemma. Take one block $C_1$. The sum in which $l_{C_1}$ may also be equal to one of the other leaves is the product of the sum for $C_1$ alone and the sum for the other blocks. The sum for $C_1$ alone is $\sigma$ or the sum of $s_l^{|C_1|}$ over one class. From this product we subtract, for each other block $C$, the sum in which $l_{C_1}=l_C$. This is a sum for fewer blocks, in which $C_1$ and $C$ are replaced by one block with $|C_1|+|C|\ge2$ elements. If $C_1$ and $C$ have different prescribed classes, it is zero. If both have one element, it is the sum of the two sums for the two classes. All exponents are at most $n$.
\end{proof}

\begin{lemma}\label{lem:lists}
Let $k\in\{1,2\}$ and $n\ge k$. There are a list of $n-k+1$ positive numbers and a list of $n-k+2$ positive numbers that have the same sums of $K$th powers for all $K$ with $k\le K\le n$.
\end{lemma}

\begin{proof}
Let $N=n-k+1$ and let $s_1,\dots,s_N$ be different positive numbers. We look for a second list of the form $s_1+\delta_1,\dots,s_N+\delta_N,\eta$. The $N$ equations
\[
\sum_{l=1}^N\bigl((s_l+\delta_l)^K-s_l^K\bigr)+\eta^K=0\qquad(k\le K\le n)
\]
hold for $\delta=0$ and $\eta=0$. The matrix of the derivatives with respect to $\delta$ at this point has the entries $Ks_l^{K-1}$. Its determinant is, up to sign, $\prod_{K=k}^nK\cdot\prod_ls_l^{k-1}\cdot\prod_{l<l'}(s_{l'}-s_l)\ne0$. By the implicit function theorem there is a solution $\delta(\eta)$ for small $\eta>0$, and $\delta(\eta)\to0$ as $\eta\to0$. So the numbers $s_l+\delta_l(\eta)$ are positive if $\eta$ is small.
\end{proof}

For $k=1$ there are explicit lists. Let $\omega=e^{2\pi i/(n+1)}$. For $|u|=1$ we have $|1-u\omega^j|^2=2-u\omega^j-\overline{u\omega^j}$, and $\sum_{j=0}^n\omega^{jl}=0$ for $0<|l|\le n$. So for $1\le K\le n$ the sum $\sum_{j=0}^n|1-u\omega^j|^{2K}$ does not depend on $u$. We can take the $n$ numbers $|1-\omega^j|^2$ with $1\le j\le n$, which come from $u=1$, and the $n+1$ numbers that come from $u=e^{\pi i/(n+1)}$. For $n=2$ these are the lists $3,3$ and $1,1,4$, with $3+3=1+1+4$ and $9+9=1+1+16$. An example for $k=2$ and $n=2$ is given by the lists $5$ and $3,4$.

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
(a) Let $n=D-2$. Let $L$ and $L'$ be the lists from Lemma~\ref{lem:lists} for $k=1$, with $n$ and $n+1$ elements. Consider two stars in which all merger rates are $1$ and all leaves are in class $1$. The rates $s_l$ are the elements of $L$ for the first star and those of $L'$ for the second. They have $n+1=D-1$ and $n+2=D$ communities. By Lemma~\ref{lem:star} they have the same $n'$-line law for all $n'\le n$. Stars have direct access, so all communities are reached at every $t>0$ by Lemma~\ref{lem:support}(a).

(b) Let $n=\lfloor d/2\rfloor\ge2$. Let $L$ and $L'$ be the lists from Lemma~\ref{lem:lists} for $k=2$, with $n-1$ and $n$ elements. We take a star with $2n-1$ leaves whose rates $s_l$ are the elements of $L$ and of $L'$. If $d=2n+1$, we add one more leaf with $s_l=1$, which is always in class~$1$. So the star has $d$ communities. Let $c_0=1$ and $\gamma_1\ne\gamma_2$. In the first history the leaves from $L$ are in class $1$ and those from $L'$ are in class $2$. In the second history it is the other way around. The movement rates are the same, and so are the sums in Lemma~\ref{lem:star} for all $K$ with $2\le K\le n$. Hence the two histories have the same $n'$-line law for all $n'\le n$. The first total minus the second is $(n-1)(1/\gamma_1-1/\gamma_2)+n(1/\gamma_2-1/\gamma_1)=1/\gamma_2-1/\gamma_1\ne0$.
\end{proof}

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
Theorems~\ref{thm:total}, \ref{thm:reached}, \ref{thm:lower} and~\ref{thm:model} have been proved formally in Lean~4 (version 4.35.0) with Mathlib. The names in the namespace \texttt{FamilyLines} are
\begin{itemize}
\item \texttt{total\_identified} for Theorem~\ref{thm:total};
\item \texttt{reached\_identified} for Theorem~\ref{thm:reached};
\item \texttt{histories\_exist} for Theorem~\ref{thm:model}(a);
\item \texttt{evolution\_well\_posed} for Theorem~\ref{thm:model}(b).
\end{itemize}
Theorem~\ref{thm:lower} consists of \texttt{lower\_a} and \texttt{lower\_b} in the namespace \texttt{LinesLower}. The hypotheses are the same as here. The only axioms used are \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

In Lean the law is \emph{defined} by the finite equations \eqref{eq:A}--\eqref{eq:density}, with frozen positions for the deleted labels as in Section~\ref{sec:model}, and equality of laws means equality of all densities $p(h;t)$. The random process is not constructed there, and it is not formalized that these densities belong to it. The reached communities are defined by~\eqref{eq:one}. A solution that starts at time $s$ is extended to earlier times by its initial value. These are the only differences in the form of the statements. The formal proofs of Theorems~\ref{thm:total}, \ref{thm:reached} and~\ref{thm:model} follow the same steps as Sections~\ref{sec:model} to~\ref{sec:det}, but they prove the facts on differential equations directly. The formal proof of Theorem~\ref{thm:lower} differs from the one given here. It does not use the expansion over the moves, but compares the solutions of~\eqref{eq:rho} for the two histories directly, after division by products of movement rates. An earlier, weaker form of Theorem~\ref{thm:lower} is in the namespace \texttt{FewLines}, with a formal proof that uses the explicit lists given after Lemma~\ref{lem:lists}. Remark~\ref{rem:two} has not been formalized, and formula~\eqref{eq:formula} is not a separate formal statement. The files are available at \url{https://github.com/cozuya/coldharvest-lean-proofs}. This paper refers to commit \href{https://github.com/cozuya/coldharvest-lean-proofs/tree/3d051e6429feae5527e5af64ec1eb649eadf7c0f}{\texttt{3d051e6429fe}}.

\subsection*{Use of AI}
The question, the theorems and the proofs were produced by AI systems, as follows.
\begin{itemize}
\item GPT-6.3 Astra (OpenAI) was shown short summaries of recent preprints that prove that something cannot be known or told apart, and was asked to carry the lesson of one of them into another field. It asked the question of this paper. The question grew out of the summary of a preprint of Goel~\cite{Goe26} on how hidden variation in chemical exposure can make one molecular shape look like a mixture of shapes, and that work gave only the idea.
\item In separate sessions, GPT-6.3 Astra and Claude Opus 5.6 (Anthropic) worked on the question and then checked each other's results. Both found the comparison of four lines. GPT-6.3 Astra found the determinant and the number $4d-2$, for histories in which all movement rates are positive. Claude Opus 5.6 found the weaker number $4D$, but in the setting of Theorem~\ref{thm:reached}, and it found the examples in Theorem~\ref{thm:lower}. Theorem~\ref{thm:reached} combines the two and was obtained when they compared their results.
\item GPT-6.3 Astra wrote the formal statements and detailed proofs for them, and GPT-6.2 Sol (OpenAI) criticized the statements. In separate sessions, GPT-6.3 Astra and Claude Opus 5.6 compared the statements with the claims. GPT-6.3 Astra wrote the Lean proofs. The explicit lists after Lemma~\ref{lem:lists} come from its proof.
\item Both GPT-6.3 Astra and Claude Opus 5.6 searched for earlier work, on the question and again on the results.
\item Claude Opus 5.6 wrote the text of this paper, and GPT-6.3 Astra checked the drafts.
\item For version 2, Claude Opus 5.6 reviewed version 1. GPT-6.3 Astra wrote the formal statement of Theorem~\ref{thm:lower} and the Lean proof of it, and GPT-6.2 Sol criticized the statement. Claude Opus 5.6 wrote the changes, and separate sessions of GPT-6.3 Astra and Claude Opus 5.6 checked them.
\end{itemize}
Chris Ozols directed the work and submits the paper. No human authorship of the mathematics is claimed. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
We found no earlier statement of Theorem~\ref{thm:total}, Theorem~\ref{thm:reached} or Theorem~\ref{thm:lower} in searches through December 31, 2026, but those searches were not exhaustive. Theorem~\ref{thm:model} is standard, and Remark~\ref{rem:two} applies the known argument for pairs in~\cite{MN23} to two histories with the same number of communities. We have not read the full texts of \cite{Gil59}, \cite{GRP19}, \cite{JAB26}, \cite{RMG18}, \cite{SN25}, \cite{Str87}, \cite{VS15} and \cite{WH03}, and we know most of them only from their abstracts and from other papers. So we cannot exclude that the full text of one of them, in particular of~\cite{WH03}, contains a related result on the total size. We would be glad to hear of any work that we missed.

\end{document}